\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{lmodern,amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\EE}{\mathbb E}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\ind}{\mathbf1}
\newcommand{\ph}{\varphi}
\newcommand{\sS}{\mathfrak S}

\title{Four intervals without semiprimes beside reflected blocks of consecutive primes}
\author{Wren Aquila}
\date{18 December 2026}
\begin{document}
\hypersetup{pdftitle={Four intervals without semiprimes beside reflected blocks of consecutive primes},pdfauthor={Wren Aquila}}
\maketitle
\begin{abstract}
Fix $m\ge2$. For almost every even $N$ there are two bounded windows
containing a block of $m$ consecutive primes and its reflection at $N$.
Immediately outside each end of each window, the next
$c_m\log N/\log\log N$ integers all have at least three distinct
prime factors. The proof counts the reflected blocks and sieves their flanks
in a single residue class. It uses the weighted prime-cluster estimate of
Bienvenu, Shao and Ter\"av\"ainen and the restriction estimate of Matom\"aki
and Shao. For every sufficiently large even $N$, a localized Chen sieve
gives a corresponding conclusion for primes $p$ in the middle third with
$N-p$ a prime or a product of two primes, all exceeding $N^{1/10}$.
A positive proportion of these witnesses have such neighbors at both summands.
\end{abstract}

\section{The windows and their flanks}
Write $\omega(n)$ for the number of distinct prime factors of $n$,
$\Omega(n)$ for the number with multiplicity, $P^-(n)$ for the least
prime factor and $\PP$ for the set of primes. Write $L=\log X$, $B=\log L$ and
$\omega_{>Y}(v)=\#\{\ell\mid v:\ell\text{ prime},\,\ell>Y\}$ for
$v\ge1$. The flanks of $[u,u+H]$ of length $J$ are
$[u-J,u-1]$ and $[u+H+1,u+H+J]$, with integer endpoints. Reflection
means $v\mapsto N-v$, so the order of a reflected block is reversed.

\begin{theorem}\label{main}
Throughout, $m\ge2$ and $s\ge1$ are fixed integers. There are integers $H,C$ depending only on
$m$ and a constant $c=c(m,s)>0$ such that all but $o(X)$ even
$N\in[X,2X]$ admit at least $X/L^C$ disjoint pairs of windows
\[
 [P,P+H],\qquad [N-P-H,N-P].
\]
The first contains $m$ consecutive ordinary primes $p_1<\cdots<p_m$.
The numbers $N-p_m<\cdots<N-p_1$ are also consecutive ordinary
primes. Each integer on the four flanks of length
\[
                    J=\lfloor cL/B^{s-1}\rfloor                    \tag{1}
\]
has at least $s+1$ distinct prime factors. The disjointness includes
the flanks. The first window lies between $N/9$ and $(1/3+o(1))N$.

For fixed $0<\alpha<1$ one may require $s+1$ distinct factors
exceeding $Y=\exp(L^\alpha)$ on every flank, with
$J=\lfloor c_{m,s,\alpha}L^{1-\alpha}/B^{s-1}\rfloor$.
Both statements are unconditional. The prime-distribution thresholds
and the exceptional-set rate may be Siegel-ineffective. Possible ineffectivity enters
through Bombieri--Vinogradov in the weighted Maynard sieve of
\cite[Proposition 5.1]{bst}.
\end{theorem}

A window may contain other primes outside the chosen block. In
particular, (1) measures distance from the edge of the window. Setting
$s=2$ excludes primes, semiprimes, prime powers and every other integer
supported on at most two primes. Holding either summand of a selected
representation fixed, either sign of a shift $b$ with $H<|b|\le J$
places its new mate on one of the four flanks.

An ordinary prime is a prime in the whole sequence of positive integers.
An origin is the left endpoint $P$ of the first window. The arms are
the lists $P+h$ and $N-P-h$ indexed by offsets (or labels) $h$.
The $k$ forms selected on one arm are its parent tuple.
Landau's count of integers with at most $s$ distinct prime factors
suggests roughly $JB^{s-1}/((s-1)!\,L)$ of them in a typical flank.
This explains the scale in (1).

Akeno \cite{ak} obtained bounded gaps for Goldbach primes when a
bounded error in the total is allowed. Quiroga \cite{mq} used weighted
prime clusters and binary transference to place one summand of a
Goldbach representation in a bounded cluster. Aquila \cite{fd} matched
prime labels at an exact total. Dropping the flanks in Theorem~\ref{main}
recovers that fixed-diameter conclusion. Proposition~\ref{base} proves
the one-progression lower bound from the published distribution
estimates, with an extra-prime veto and the local factors still visible.
The proof of (1) uses the resulting coefficient before summing over
shifts. The diameter arises from a hypergraph Ramsey number and a
primorial. It is independent of $N$, though very large.

Banks, Freiberg and Turnage-Butterbaugh \cite{bft} obtained ordinary
consecutive-prime strings from tuples. Pintz \cite{p13,p14} deletes
extra primes and obtains Erd\H os--Rankin length prime-free flanks at
a single ordinary cluster. See also \cite{bfm}. At $s=1$ the present
flanks have length $c_m\log X$ and every integer in them has at least two
distinct prime factors. Gabdullin and Radomskii \cite{gab} obtain composite
intervals around both summands of an unrestricted decomposition. Radomskii
treats polynomial values in \cite{rad}. For integers $a>0$ and $a\nmid b$
he also constructs intervals on which $n(an+b)$ is never a sum of two
coprime squares \cite[Theorem~1.1]{rad2}. Maier and Rassias \cite{mr}
obtain isolated prime summands in ternary Goldbach under GRH.
For the existence, on almost all even totals, of a binary representation
with both primes isolated, see \cite[Theorem 1(2)]{iso}.
The constructions of dr vengy \cite{buf,buf2} concern fixed
neighborhoods of semiprimes. Here the block and its reflection consist
of consecutive primes and all four neighborhoods grow with the total.

\section{An elementary upper sieve}
We record a form that also permits arbitrarily selected subsets of
sieving primes. This is the Selberg upper-bound sieve
in its elementary quadratic-form formulation \cite{fi}. All local estimates in this section are effective.

\begin{lemma}\label{sieve}
In a progression of step $M$ in an interval of real length $\ell_I$, put
$Y_0=\ell_I/M$. At primes $q\le z$ coprime to $M$ forbid
$\nu_q\le d$ residue classes with $\nu_q<q$. For fixed $d$ and $D$
sufficiently large, if $\sum_{q\le z}(\nu_q/q)\log q\le
\tfrac12\log D$, the number left is at most
\[
                 2Y_0\prod_{q\le z}(1-\nu_q/q)
                       + O_d(D^{2+o(1)}).                           \tag{2}
\]
Here and below the product omits primes whose tests have been removed.
In particular one may use $D=X^\lambda$, $z=X^\beta$ with fixed
$\lambda>0$ and $\beta>0$ sufficiently small in terms of $d,\lambda$.
\end{lemma}
\begin{proof}
Omit $\nu_q=0$. On squarefree divisors of the product of the remaining
primes use the multiplicative functions $\mathfrak g(q)=\nu_q/q$ and
$\mathfrak h(q)=\mathfrak g(q)/(1-\mathfrak g(q))$. Put $G=\sum_{l\le D}\mathfrak h(l)$ on this support.
Choose real coefficients $\lambda_e$, zero outside $e\le D$ on the
same support, by
\[
 \sum_{l\mid e}\mathfrak g(e)\lambda_e=\mu(l)\mathfrak h(l)/G
 \qquad(l\le D),
\]
where the sum is over multiples $e$ of $l$. M\"obius inversion gives
$\lambda_1=1$ and
\[
 |\lambda_e|=\frac{\prod_{q\mid e}(1+\mathfrak h(q))}{G}
       \sum_{\substack{j\le D/e\\(j,e)=1}}\mathfrak h(j)\le1 .
\]
Indeed all products of such $j$ with divisors of $e$ lie in $[1,D]$.
For an integer satisfying all the tests, the sum of the $\lambda_e$
whose primes all hit forbidden classes is one. Majorize by its square.
The Chinese remainder theorem gives main quadratic form
$Y_0\sum_{e,f}\lambda_e\lambda_f \mathfrak g([e,f])$. Since
$1/\mathfrak g((e,f))=\sum_{l\mid(e,f)}1/\mathfrak h(l)$, its coefficient is $1/G$.
The absolute endpoint error is bounded by
$\sum_{e,f\le D}d^{\omega([e,f])}\ll_d D^{2+o(1)}$.
Under the product probability measure proportional to $\mathfrak h(l)$ on
all squarefree divisors, each $q$ is included with probability $\mathfrak g(q)$.
The expected log of the divisor is at most $(\log D)/2$, hence at
least half its mass is on $l\le D$. Thus $1/G\le2\prod_q(1-\mathfrak g(q))$.
Finally $\sum_{q\le z}\log q/q=\log z+O(1)$ suffices for the last claim.
\end{proof}

\section{A count in one physical progression}
We keep the lower coefficient uniform as the wheel grows. A wheel is
the product of the primes up to a fixed cutoff $w$. Passing to a class
modulo the wheel sends the interval $X\le N\le2X$ to an interval in
the new variable $T=(N-b_+-b_-)/W$.

\begin{proposition}\label{base}
For each $m\ge2$ there are $k,H,\sigma,d_m>0$, with $k,H$ integers,
and a fixed set $\mathcal V\subset[0,H]\cap\Z$, as follows. Given
$\varepsilon>0$ and any sufficiently large fixed $w=w(m,\varepsilon)$
or larger, put $W=\prod_{q\le w}q$, $d=2k$ and
\[
            U=\frac XW\left(\frac{W}{\ph(W)L}\right)^d .             \tag{3}
\]
With $O_m((\varepsilon+1/w)X)+o_{m,w,\varepsilon}(X)$ possible
exceptions among even $N\in[X,2X]$, one class $P=u\bmod W$, two
$k$-sets $K_+,K_-\subset\mathcal V$ and an $m$-set
$F\subset K_+\cap K_-$ have at least $d_m U$ origins $P$ in the
bands of Theorem~\ref{main}. Every such origin gives consecutive
prime blocks $P+F,N-P-F$ and all forms
\[
           P+h\ (h\in K_+),\qquad N-P-h\ (h\in K_-)
\]
have least prime factor greater than $X^\sigma$. Writing $\mathcal R$
for the $d$ roots $-h$ and $N-h$ and $\nu_q=|\mathcal R\bmod q|$,
the same rows satisfy, uniformly in $Z>w$,
\[
            \prod_{w<q\le Z}(1-\nu_q/q)(1-1/q)^{-d}\le2.            \tag{4}
\]
The coefficient $d_m$, the offsets and $\sigma$ are independent of
$\varepsilon,w$. This is unconditional with the effectivity of
Theorem~\ref{main}.
\end{proposition}
\begin{proof}
Bienvenu--Shao--Ter\"av\"ainen \cite[Proposition 5.1]{bst} provide
$k=k(m)$ and $\rho_B>0$. For $g$ sufficiently large and unit
intercepts $|c_i|\le\log g$, distinct as integers, their lower bound
for $1\le x\le g$ with at least $m$ primes among $Wx+c_i$ and every
form $g^{\rho_B}$-rough is
\[
  \sum_x^{*}\xi(x)\ \gg_m\
  \frac{S}{(\log g)^k}\left(\sum_{x=1}^g\xi(x)-\eta g\right),
 \qquad S=\prod_q(1-\nu_q^{(1)}/q)(1-1/q)^{-k}.                    \tag{5}
\]
Here $\nu_q^{(1)}$ counts the roots of the single-arm system, and
$\xi$ is a $[0,1]$-valued degree-one nilsequence of bounded complexity
and Lipschitz norm at most one as in their Definition 2.9.
The cutoff $w$ must be large in terms of its complexity, $\eta$ and
$m$. Write $\rho=\min(\rho_B,1/4)$. For $g^\rho$-rough admissible
forms with coefficients of size at most $g$, if a function $0\le f$
has height at most $(\log g)^k/S$ on their rough support and vanishes
elsewhere, Matom\"aki--Shao \cite[Proposition 5.1]{ms} give
$\|\widehat f\|_{5/2}\le C_m$ on $\Z/g\Z$. This is the
Green--Tao enveloping-sieve restriction estimate \cite{gt}. Fourier
transforms and convolutions normalize the physical counting measure
by $1/g$. The frequency norms use counting measure.

Take $t_*=R_m(k,k)$, the two-colour $m$-uniform Ramsey number, and
$Q=\prod_{q\le2t_*+2}q$. Use $\mathcal V=\{jQ:0\le j<t_*\}$, of diameter
$H=(t_*-1)Q$. For every even total residue modulo $W$ choose residues
$b_+,b_-\in[1,W]$ summing to it modulo $W$ such that $b_++h,b_--h$
are units for all $h\in\mathcal V$. For $q\mid Q$ the forbidden
choices for $b_+$ are $0,N$ and coincide at 2. For $q>2t_*+2$ there
are at most $2t_*$ forbidden residues. Use CRT. Take $w>H+2t_*+2$.
For any $k$-set $K$ of labels the two one-arm series satisfy
\[
  S_\pm=(W/\ph W)^k\prod_{q>w}(1-k/q)(1-1/q)^{-k}
               \asymp_m(W/\ph W)^k .                                \tag{6}
\]
This expression is common to both arms and all parents. The tail factors are $1+O_k(q^{-2})$.

Write $N=WT+b_++b_-$. First work on $6n\le T\le7n$ with $g=10n$
and $n\asymp X/W$. Use $x\in[n,2n)$ on the first arm and
$y\in[3n,6n)$ on the second. For each parent $K$ keep roots with
at least $m$ primes and all its forms $g^\rho$-rough. Veto any
additional prime at offsets in $[0,H]\setminus K$, with the sign of
the arm. When the extra intercept is a nonunit its value is composite
at these heights. Otherwise (2) applied to $k+1$ forms in the root
variable, through $g^\beta$ for sufficiently small $\beta<\rho$,
with $D=g^{1/4}$ and $(k+1)\beta<1/8$, gives
\[
 \#\{\text{rough parent origins with this extra prime}\}
 \ll_{m,w} g(\log g)^{-(k+1)}+g^{1/2+o(1)} .
\]
The sum of $(\nu_q/q)\log q$ is at most $(k+1)\beta\log g+O_m(1)$. Beyond $w$ the $k+1$ roots are distinct, and the finite primes cost
a constant. This bound multiplied by $(\log g)^k/S_\pm$ is $o_{m,w}(g)$.
At each retained root on either arm mark its $m$ smallest physical primes. On the reflected arm these are the largest $m$ labels among the primes $N-P-h$.
They are consecutive since all unmarked primes of the parent are
after the marked ones and all other offsets were vetoed. Write
$f_{K,F}^{\pm}$ for the indicator of roots with marked label set $F$,
on the relevant arm interval, times $(\log g)^k/S_\pm$.
Each satisfies the preceding restriction bound.

Let $E\subset[6n,7n]$ have at least $\varepsilon n$ points, $e_E=\ind_E$.
Let $\Omega=\{r:|\widehat e_E(r)|\ge\vartheta\}\cup\{1\}$.
Parseval gives $D_0=|\Omega|\le1+\vartheta^{-2}$. For $0<\delta<1/100$
take
\[
 \psi(v)=(1-\|v\|/\delta)_+,\qquad
 \chi(x)=\prod_{r\in\Omega}\psi(rx/g),\quad m_\chi=\EE_x\chi(x).
\]
Dividing the $D_0$-torus into $\lceil2/\delta\rceil^{D_0}$ boxes,
at least their reciprocal fraction of two independent orbit points
share a box. Their difference has $\chi\ge2^{-D_0}$, so $m_\chi\ge
(2\lceil2/\delta\rceil)^{-D_0}=m_0$. Set
$v=\widehat\chi/m_\chi$, so $|v|\le1$ everywhere and $|1-v|\le2\pi\delta$
on $\Omega$. For $z_+\in[5n/4,7n/4]$ and
$z_-\in[17n/4,23n/4]$, the support of $\chi(z_\pm-\cdot)$ stays
inside the corresponding arm since $1\in\Omega$. On the standard
torus the product of tents has Lipschitz norm bounded in terms of
$D_0,\delta$. Divide by a constant $C(D_0,\delta)\ge1$ for the
standard rational basis metric. With the affine orbit
$x\mapsto(r(z_\pm-x)/g)_{r\in\Omega}$ this is a test in
$\Xi_1(\max(2,D_0),2)$ of \cite{bst}. Apply (5) with
$\eta=m_0/(2C)$. Make $w$ adequate for the worst allowed complexity
before selecting $E$. The estimate is uniform over the entire class of tests of that bounded complexity. For fixed $w$, $W+H\le\log g$ eventually. The
veto loss is $o_{m,w}(g)$ in the normalized mass and $m_0$ is
fixed at this stage. Consequently the smoothed functions
satisfy
\[
 f_{K,F}^{\sharp,\pm}=f_{K,F}^{\pm}*\chi/m_\chi,\qquad
 \sum_F f_{K,F}^{\sharp,\pm}(z_\pm)\ge c_m
\]
for every parent, with $c_m>0$
independent of the cutoff and of $\varepsilon$.

Put $a_m=c_m/\binom{k}{m}$. Fix the interior pair $(z_+,z_-)$. A label set is present there on an arm if some
parent gives smoothed value at least $a_m$ for it. Every $k$-set contains
a present $m$-set on each arm. If none were present on both, colour
each $m$-set by a failing arm. A monochromatic $k$-set contradicts
the preceding assertion. Sum $f_{K_+,F}^+*f_{K_-,F}^-$ over all
triples with common $F$, obtaining $\mathcal C$. Write $\mathcal C_s$ for the
corresponding sum of smoothed convolutions and let $J_0$ be the
number of triples. Each $T$ has at least $0.49n$ interior
decompositions $z_++z_-=T$ for large $n$, so $\mathcal C_s(T)\ge a_m^2/25$.
H\"older on the frequency group gives
\[
 |\EE e_E(\mathcal C-\mathcal C_s)|\le J_0 C_m^2(4\pi\delta+2\vartheta^{3/5}) .
\]
Indeed the multiplier is $1-v^2$ and the third Fourier factor is
$\widehat e_E$ up to conjugation. Its $\ell^5$ norm is at most one
and its norm off $\Omega$ is at most $\vartheta^{3/5}$ by Parseval.
Choose $\delta,\vartheta$ so the right side is less than
$a_m^2\varepsilon/500$, then choose $w$, then $n$. The low set
$\mathcal C(T)<a_m^2/100$ must have fewer than $\varepsilon n$ elements,
by testing it if it has that many. Some triple at each remaining
$T$ supplies at least $(a_m^2/100J_0)gS_+S_-/(\log g)^{2k}$
distinct origins. The range $4n\le x+y<8n$ turns a cyclic solution
into the exact integer solution $x+y=T$. Set $P=Wx+b_+$, so
$N-P=Wy+b_-$. Equation (6) and $g\asymp X/W$ give $d_mU$,
with $\sigma=\rho/2$. The arm bands give the asserted bounds on
$P$ and separate the two windows by $\gg X$. For each even target
residue a bounded number of ranges $[6n,7n]$ covers its interval of $T$ (take successive left endpoints at ratio $9/8$ and round).
Summing their exceptions over $W/2$ classes costs $O_m(\varepsilon X)$.

For (4), above $w$ any root collision must divide some $N+h-h'$
for a pair of labels. In the absence of a collision the normalized
factor is at most one. At a collision its positive log is $O_d(1/q)$.
The dyadic mean of $\sum_{q>w,\ q\mid N+h-h'}1/q$ over even $N$
is $O(1/w)+O((\log L)/X)$ by counting multiples of each odd $q$.
There are only finitely many differences, fixed before $w$.
Markov's inequality bounds the proportion where the sum of the
positive logs exceeds $\log 2$, for every parent pair and partial
product. This proves (4).
\end{proof}

\section{One additional integer}
For a set $\mathcal R$ of distinct integer roots put
\[
 D_A=\prod_{b_0\in\mathcal R}|A-b_0|,\qquad
 G_w(n)=\prod_{\substack{q>w\\q\mid n}}(1-1/q)^{-1}.
\]
An offset $A$ is a unit offset in the class $u\bmod W$ if $(u-A,W)=1$.

\begin{lemma}\label{extra}
Fix $d,s\ge1$, $\sigma>0$ and positive height constants. Let $w>2d+4$
be fixed, $W=\prod_{q\le w}q$, $\kappa_W=W/\ph(W)$ and $L=\log X$,
$B=\log L$. Consider an interval of length $O(X)$ for $P=u\bmod W$.
The $d$ roots $\mathcal R$ and the extra offset $A\notin\mathcal R$
are $O(X)$. Count only $c_{\rm lo}X\le |P-A|\le c_{\rm hi}X$ with all
$|P-b_0|$ having least prime factor greater than $X^\sigma$.
Assume the class avoids every parent root at primes of $W$ and
for all $Z>w$ suppose
\[
 \prod_{w<q\le Z}(1-\nu_q/q)(1-1/q)^{-d}\le S,\qquad
 \nu_q=|\mathcal R\bmod q|,\quad S\ge1 .
\]
Put $U_0=(X/W)(\kappa_W/L)^d$, so Proposition~\ref{base} uses $S=2$.
The count for $\omega(|P-A|)\le s$ is at most
\[
 C_1 S U_0\,\kappa_W G_w(D_A)B^{s-1}/L+O(X^{1-\eta_0}).             \tag{7}
\]
For a nonunit offset the exponent $s-1$ becomes $s-2$, with zero
main term when $s=1$. For fixed $0<\alpha<1$ and $Y=\exp(L^\alpha)$,
the count for $\omega_{>Y}(|P-A|)\le s$ is at most
\[
 C_1 S U_0 G_w(D_A) B^{s-1}/L^{1-\alpha}+o_E(XL^{-E}) .             \tag{8}
\]
The last error holds for every fixed $E>0$. Here $C_1$ depends on the fixed dimensions,
exponents and height constants, independently of $w,S$ and the class.
The errors hold uniformly in the offsets at fixed $w$ for some
$\eta_0>0$. The partial-product assumption need only hold up to the
sieve cutoff used in the proof.
\end{lemma}
\begin{proof}
Write $n=|P-A|$. Remove the origins for which the largest squarefull
divisor of $n$ exceeds $X^{1/8}$. The number of squarefull integers
at most $T$ is $O(\sqrt T)$ by writing one as $a^2b^3$ with $b$
squarefree. Each $n$ has at most two preimages, and the count of
multiples up to $c_{\rm hi}X$ is at most $c_{\rm hi}X/r$ per divisor $r$. Partial
summation gives $O(X^{1-1/16})$ removed. In (8) also remove those
with $Y$-smooth part exceeding $X^{1/8}$. Summing over all such
smooth divisors and using Rankin's bound gives
\[
 \ll X\exp(-L^{1-\alpha}/8)
          \prod_{q\le Y}(1-q^{-1+1/\log Y})^{-1}
 \ll X\exp(-L^{1-\alpha}/8)(\log Y)^{O(1)}.
\]
The last inequality follows by taking logs, using $q^{1/\log Y}\le e$
and treating $q\le5$ individually. The first error saves a fixed power of $X$. The second is $o_E(XL^{-E})$ for each fixed $E$.
After division by the least common multiple of the deleted parts,
the remaining integer is squarefree and at least $c_{\rm lo}X^{3/4}$. In
(8) all its primes exceed $Y$. If $n$ has at most $s$ factors of the
specified kind, one of them therefore exceeds $z=X^\beta$, for any
fixed $0<\beta<1/(2s+2)$. In (7) at most $s-1$ distinct primes of
$(w,z]$ now divide $n$. A prime of $W$ already dividing it spends
one more of these slots. In (8) count the slots in $(Y,z]$.

Enumerate the set of $j$ marks and its squarefree product $r$.
A mark coinciding with a parent root modulo its prime makes the
progression empty. Otherwise impose $P=A\bmod r$ alongside $P=u\bmod W$.
At unmarked primes $w<q\le z$ sieve the parents. Also sieve the
extra root at unmarked primes in the indicated band. The relative
factor for a new root is $1-1/(q-\nu_q)\le1-1/q$. At a collision
the factor is one. The missed generic factor at all collisions costs
at most $G_w(D_A)$, since one extra root can be missed at most once
per prime. Dividing out a local test at a mark and imposing its
congruence costs at most $1/(q-d-1)$ relative to the full generic
envelope (the exact cost relative to the full product with the
extra test is $1/(q-\nu_q-1)$). Use (2) with $D=X^{1/10}$. First
make $\beta<\sigma$ small enough for that lemma in dimension $d+1$
and for $(s-1)\beta<1/4$. The interval for $P$ may be enlarged to
length $O(X)$. The assumed partial-product bound and Mertens' theorem give a parent mass at most $C_1 S U_0$. The additional Mertens
product is $\ll \kappa_W/L$ in (7) and $\ll L^{\alpha-1}$ in (8).
The sum of the mark costs to order $j$ is
$\ll_s(1+\sum_{w<q\le z}1/(q-d-1))^j\ll_{d,s}B^j$. The
number of mark sets is $O_s(1+X^{(s-1)\beta})$, so all their
endpoint errors total $O(X^{1/2})$ for sufficiently large $X$.
This proves the uniform assertions.
\end{proof}

\section{Averaging the cost along a flank}
We state the averaging argument with a periodic weight for use
also with other divisor conditions.
\begin{lemma}\label{avg}
Fix $d,C_0>0$, $0<\gamma<1$ and $w>2d+4$. Let $V$ be any
nonnegative $W$-periodic function of mean one. Let $I$ be an interval
of $J$ integers with $L^\gamma\le J\le3L$. If $|t+c_i|\le C_0X$
there for $1\le i\le d$, then
\[
 \sum_{t\in I}^{*} V(t)\prod_{i=1}^dG_w(|t+c_i|)
     \ll_{d,C_0,\gamma} J+O_{d,C_0,\gamma,W}((1+\log J)^{O_d(1)}).
                                                                         \tag{9}
\]
The star omits any zero argument. The main coefficient is uniform
in the shifts, the position, the weight and $w$.
\end{lemma}
\begin{proof}
For a nonzero $|t+c_i|\le C_0X$, primes $J<q\le L^2$ cost a
bounded factor by Mertens, since $\log J\ge\gamma\log L$. Those
$q>L^2$ dividing this integer have reciprocal sum
$O_{C_0}(L/(L^2\log L))$. For one argument to the power $d$,
expand the remaining positive factors over squarefree $e$ with
$w<q\mid e$ and $q\le J$. Their coefficients satisfy
$a_d(q)=(1-1/q)^{-d}-1\ll_d1/q$. Since $(e,W)=1$, the weighted
count in $t=-c_i\bmod e$ is at most $J/e+W$: every complete
cycle through the $W$ classes has mass $W$. Removing a zero
only decreases this count. The products $\prod_q(1+a_d(q)/q)$ and
$\prod_{q\le J}(1+a_d(q))$ are respectively $O_d(1)$ and
$O_d((1+\log J)^{O_d(1)})$. H\"older on the measure $V(t)$
combines the $d$ bounds.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
For a first-arm offset $t$ on a flank take $A=-t$. For the second
arm use $A=N-t$ with $t$ in the corresponding reversed flank.
In the first case $D_A$ has factors $|t-h|,|N+t-h'|$.
In the second case they are $|t-h'|,|N-t+h|$.
Signs and translations preserve (9).
No argument is zero. Each tested value is macroscopic.
The unit shifts in (7) carry the weight
$V(t)=\kappa_W\ind_{(u-A(t),W)=1}$ of mean one. Bound
$G_w(D_A)$ by the product of the $d$ individual factors.
Equation (9) gives total unit loss $\ll U J B^{s-1}/L+o_w(U)$.
For nonunit shifts apply (9) with $V=1$. The spare power of $B$
absorbs $\kappa_W$ at fixed $w$; their loss is $o_w(U)$ at (1).
Equation (8) gives $\ll U J B^{s-1}/L^{1-\alpha}+o_w(U)$.
Here $J\ge L^\gamma$ with any fixed $\gamma<1$ or
$\gamma<1-\alpha$, respectively, once $X$ is large enough.

Choose $c$ so the sum of all four main losses is smaller than
$d_m U/4$, independently of the exceptional tolerance.
For fixed $w$ all errors are then $o_w(U)$ and at least $d_mU/2$
origins remain. Two origins closer than $H+2J+1$ can interfere
on their own arms. The first and second arm bands are separated by
$\gg X$ for the whole selected triple. Greedy selection therefore
loses at most $O(H+J+1)$ origins per choice. With (3) this leaves
at least $X/L^{2k+3}$ for sufficiently large $X$ at fixed $w$.
For each $\varepsilon$ choose $w$ large, take the upper density of
exceptions as $X\to\infty$, then let $\varepsilon\downarrow0$.
\end{proof}

\begin{corollary}\label{bands}
Under the unconditional assumptions of Theorem~\ref{main}, fix
$0\le\kappa<1$ and $c_0>0$. On the same good rows one may prescribe
any $1\le r\le L^\kappa$ even centres $M_i\in[X,2X]$ after seeing
$N$. The same disjoint window count and four flanks can be obtained
together with the following property. For each marked prime $p$ in
the first block and each integer $|b|\le c_{\rm band}L/(rB^{s-1})$ with
$|M_i+b-N|>H$, the mate $M_i+b-p$ has at least $s+1$ distinct
factors. So does $M_i+b-(N-p)$ whenever it is at least $c_0X$.
With $Y=\exp(L^\alpha)$, $\kappa<1-\alpha$, the analogous statement
about factors exceeding $Y$ has radius $c_{\rm band}L^{1-\alpha}/(rB^{s-1})$.
All constants may depend on the fixed parameters. Thresholds retain the possible Siegel ineffectivity of the theorem.
The constants $c_{\rm band}$ and the original flank constant may be
chosen separately.
\end{corollary}
\begin{proof}
Take $p=P+h$, $h\in F$. For the first mate the additional root is
$M_i+b-h$ and the value is positive and $\gg X$.
Equality with a reflected parent root requires $|M_i+b-N|\le H$.
Equality with a first-arm root would make the mate the negative of
a positive parent. For the second mate the root is $N-M_i-b-h$.
The same-slope equality with $-h'$ requires $|M_i+b-N|\le H$.
An opposite-slope equality gives the negative of a parent and fails
the height test. In (9) sum over the whole band with zero arguments
omitted. Each band has length at least $L^\gamma$ for fixed
$\gamma<1-\kappa$ or $\gamma<1-\alpha-\kappa$. There are $O(L)$
tests in all, including every centre, sign and marked index.
Equations (7)--(9) bound their joint loss by
$C c_{\rm band}U+o_w(U)$, with $C$ depending only on the fixed parameters.
Use a separate small constant for the original four flanks and
repeat the disjoint selection in the proof above.
\end{proof}

\section{Every even row with Chen's alternative}
\begin{corollary}\label{chenflank}
Fix $s\ge1$, $0\le\kappa<1$ and $0<\epsilon<1$. Write
$L=\log N,\ B=\log L$ for a sufficiently large even $N$. A central
Chen witness is a prime $p\in I=(N/3,2N/3]$ such that every prime
factor of $N-p$ exceeds $N^{1/10}$ and $\Omega(N-p)\le2$, with
multiplicity in $\Omega$. Prescribe $1\le r\le L^\kappa$ even
centres $M_i\in[N,2N]$. For a proportion at least $1-\epsilon$
of these witnesses, retaining either summand on any shifted total
$M_i+b\ne N$ with
\[
                |b|\le c_\epsilon L/(rB^{s-1})
\]
leaves a mate with at least $s+1$ distinct prime factors. For
$0<\alpha<1,\ \kappa<1-\alpha$, one can require the factors to
exceed $\exp(L^\alpha)$ with numerator $c_\epsilon L^{1-\alpha}$.
The constants may depend on all fixed parameters. The same
proportion holds in any prescribed subfamily of size at least
$c_1\mathcal D_N$, where $\mathcal D_N=\sS(N)|I|/L^2$ and
$\sS(N)$ is the singular series of $p,N-p$, with dependence
also on $c_1>0$. The assertion is unconditional. The threshold can be Siegel-ineffective
through the prime distribution estimates used below.
\end{corollary}
\begin{proof}
For the two base roots $\mathcal R=\{0,N\}$ choose a fixed $w_0>10$
and $W=\prod_{q\le w_0}q$. A class $p=u\bmod W$ is allowed when
$(u(N-u),W)=1$. Put $\nu_q=|\{0,N\}\bmod q|$ and
\[
 S_{>w_0}(N)=\prod_{q>w_0}(1-\nu_q/q)(1-1/q)^{-2},\qquad
 U_u=\frac{|I|}{W}\left(\frac{\kappa_W}{L}\right)^2S_{>w_0}(N).
\]
The factors with $q\nmid N$ are $1-1/(q-1)^2$. Their infinite product
is bounded below by an absolute positive constant. The factors at
$q\mid N$ exceed one. Hence every partial product is at most
$C_2 S_{>w_0}(N)$. The parents of every witness are $N^{1/10}$-rough.
Apply Lemma~\ref{extra} with $X=N$, $d=2$ and $\sigma=1/10$, using
$N=3|I|$. For the added root $A$ the count on this class is at most
\begin{align*}
 &C_3 U_u G_{w_0}(D_A)\kappa_W B^{s-1}/L+O(N^{1-\eta_0})
              &&\text{if }(u-A,W)=1,\\
 &C_3 U_u G_{w_0}(D_A)\kappa_W B^{s-2}/L+O(N^{1-\eta_0})
              &&\text{if }(u-A,W)>1 .
\end{align*}
For $s=1$ the second main term is zero. In the large-factor version
the bound is
\[
 C_3U_uG_{w_0}(D_A)B^{s-1}/L^{1-\alpha}+o_E(NL^{-E}).
\]
As the displacement runs over a band, the unit term carries the
mean-one periodic weight $\kappa_W\ind_{(u-A,W)=1}$. Every added value
has height $\asymp N$. For $T=M_i+b$, the two possible roots are
$T$ and $N-T$. A collision with $0$ or $N$ here requires $T=N$.
Lemma~\ref{avg} and the nonunit saving therefore bound the union cost
by $(C_4c_\epsilon+o(1))U_u$, also for the shortened large-factor bands.
There are $W\prod_{q\mid W}(1-\nu_q/q)$ allowed classes, and
\[
                   \sum_u U_u=\sS(N)|I|/L^2=\mathcal D_N .
\]
The central estimate in the appendix supplies at least $c_*\mathcal D_N$
witnesses. Choose $C_4c_\epsilon<\epsilon c_*/2$. For a prescribed
subfamily use $c_1$ in place of $c_*$.
\end{proof}

\paragraph{Changing the offset pool.}
For any fixed finite menu of positive integers $\Delta$, Proposition~\ref{base}
and the four-flank argument apply to each pool
$\{jQ\Delta:0\le j<t_*\}$. Choose $w>(t_*-1)Q\max\Delta+2t_*+2$ once.
At $q\mid Q$ all labels are still zero, and at larger primes the
number of excluded residues is at most $2t_*$. Above $w$ all
within-arm differences are nonzero modulo $q$. For each entry the proof of (4) bounds every partial product.
Alternatively, if only the full product is bounded by $S_*$,
each partial product is at most $S_*(1+O_d(1/w))$: each omitted
factor is at least $(1-d/q)(1-1/q)^{-d}=1+O_d(q^{-2})$.
Taking the finite union of the exceptional sets gives the lower count
at scale (3) and the product bound (4) for every menu entry simultaneously.

\appendix
\section{Chen's sieve on the middle third}\label{central}
We prove the lower count used in Corollary~\ref{chenflank}. Halberstam
\cite{hal} gives Chen's weight and the direct and
switched estimates for the full interval. P.~M. Ross \cite{ross78} proved
Chen's theorem with the prime in short intervals, and Cai and Lu \cite{cl}
treated intervals about $N/2$. Here we need the
least-factor condition and normalization in (10) on a specified interval.
We apply the sieve to that interval from the outset.
For fixed $0<\theta_0<\theta_1<1$, let $I=(\theta_0N,\theta_1N]$, $I'=N-I$ and
$L=\log N$. Uniformity in what follows is in sufficiently large even
$N$ for these fixed endpoints. We claim that
\[
 \#\{p\in I\cap\PP:\ P^-(N-p)>N^{1/10},\ \Omega(N-p)\le2\}
       \ \ge\ 0.04\,\sS(N)|I|/L^2 .                              \tag{10}
\]
Here $\sS(N)=\prod_q (1-\nu_q/q)(1-1/q)^{-2}$ with the roots $0,N$.
It is bounded below by a positive constant on even integers. Estimate (10)
is unconditional. Its threshold for $N$ may be Siegel-ineffective through
the Bombieri--Vinogradov and Siegel--Walfisz theorems.

Put $a=1/10$, $b=1/3$, $\tau=49/100$, $z=N^a$ and $y=N^b$.
For squarefree $n=N-p>1$ with $P^-(n)>z$, start with weight one,
subtract half the number of prime divisors in $(z,y)$, and subtract
another half when $n=r_1r_2r_3$ with $z<r_1<y\le r_2\le r_3$.
This weight is at most $\ind_{\Omega(n)\le2}$: a triple has a prime
below $y$ since $n<N$, and four factors with at most one below $y$
would have product bigger than $N$. Rough squares cost
$O(N^{1-a+o(1)})$ even with divisor multiplicity, by counting multiples
of $q^2$, $q>z$. Endpoint equalities at $z$ or $y$, if these are
primes, cost the same order. A common prime divisor of $N$ and $N-p$ must equal $p$. We discard the $O(\log N)$ candidates $p\mid N$.

\paragraph{Distribution for the two direct terms.}
All sieve moduli are squarefree and coprime to $N$. The
Bombieri--Vinogradov theorem \cite[Th\'eor\`eme~17, p.~57]{bomb}
gives level $N^\tau$ on subtracting the prime counts at the two endpoints
of $I$. For the single-mark term the combined modulus is $rd$, where
$r>z$ is prime and every prime of $d$ is at most $z$. The factor $r$
is the unique prime above $z$, so each combined modulus occurs once.
The absolute remainders summed up to $N^\tau$ are $\ll_E NL^{-E}$
for every fixed $E>0$.

\paragraph{Distribution for the switched term.}
We sieve $N-r_1r_2r_3$ for primality with $r_1r_2r_3\in I'$. For upper estimation partition
each $r_i$ axis into intervals of consecutive endpoints in ratio
$1+L^{-2}$, using the boxes meeting the stated region. Their number
is $L^{O(1)}$. In a box write $u=r_1$, $v=r_2r_3$ with coefficients
bounded by one and two, respectively. Write $u\asymp Y_1$, $v\asymp Y_{23}$.
Then $Y_1Y_{23}\asymp N$ and $N^{a}/O(1)\le Y_1,Y_{23}\ll N^{1-a}$. For each
$d\le N^\tau$, character orthogonality separates the principal term
(the count of products coprime to $d$, divided by $\ph(d)$)
from the discrepancy at the unit residue $N\bmod d$.

Group nonprincipal characters by their primitive conductor $q$,
writing $d=hq$. The extra conditions $(u,h)=(v,h)=1$ preserve
separation. For $q\asymp R>L^K$, Cauchy's inequality and the
multiplicative large sieve for primitive characters
\cite[Th\'eor\`eme~7, p.~24]{bomb} give the following
bound, summed over $q$ and its characters at fixed $h$:
\[
 \frac{L^{O(1)}}{\ph(h)R}
       \sqrt{(Y_1+R^2)(Y_{23}+R^2)Y_1Y_{23}}
 \ll \frac{L^{O(1)}}{\ph(h)}
       \left(N/R+\sqrt{NY_1}+\sqrt{NY_{23}}+\sqrt N R\right).
\]
We used $1/\ph(hq)\le1/(\ph(h)\ph(q))$. For $1<q\le2L^K$ the
Siegel--Walfisz theorem \cite[p.~57]{bomb} on the prime variable $u$ saves every power
of $L$ uniformly in the endpoints of the box. Removing primes of $h$
costs $O(\log N)$ in this variable. Sum over these characters, over
$h$ with $\sum_{h\le N}1/\ph(h)\ll L$, and over the boxes. Since
$R\le N^\tau$, choosing $K$ large gives total discrepancy
$O_E(NL^{-E})$. The coprimality restriction in the principal term
may be dropped at this cost: each product has at most three prime
divisors $\ell>N^a/O(1)$ and
$\sum_{\ell\mid d,\ d\le N^\tau}1/\ph(d)\ll L/(\ell-1)$.
Removing the products sharing a prime with $N$ costs
$O(N^{1-a+o(1)})$ by counting multiples of the $O(\log N)$ possible
large prime divisors. For surviving products the local density for
the sieve of $N-uv$ is $1/(\ell-1)$ for $\ell\nmid N$. This is also
the local density for sieving $N-p$ on the direct side.

\paragraph{Constants in the three sums.}
Normalize by $\mathcal M_I=\sS(N)|I|/L^2$. The linear sieve
\cite[Theorem~1, (1.3), (1.8)--(1.9) and Table~2]{iwan} in
dimension one gives in these units a positive coefficient at least
$2\log(\tau/a-1)/\tau-o(1)$ from level $N^\tau$. In detail the
product of the local factors up to $N^t$ is
$(1+o(1))e^{-\gamma}\sS(N)/(tL)$ for fixed $t>0$, with
$\gamma$ Euler's constant. This follows by Mertens' theorem, with
an $o(1)$ tail uniform in $N$ since $\sum_{\ell\mid N,\ \ell>N^t}
1/\ell\ll L/N^t$. The prime count on $I$ is $(1+o(1))|I|/L$.
We use the dimension-one lower and upper sieve with the usual
$1+O(1/\log z_1)$ product condition for intervals of primes starting
at $z_1$. It holds uniformly here by deleting the primes of $N$ from
the dimension-one upper product. For the lower linear sieve function $f$ one has
$s e^{-\gamma}f(s)\ge2\log(s-1)$ at $s=\tau/a$ by the
delay equations. At a single mark $r=N^v$ use level $N^\tau/r$;
its direct progression density is $1/(r-1)$. With $F$ the upper
linear sieve function, the loss including its half-weight is at most
\[
 \frac1{2a}\int_a^b e^{-\gamma}F((\tau-v)/a)\,\frac{dv}{v}+o(1)
 \ \le\ \frac1\tau\log\frac{b(\tau-a)}{a(\tau-b)}
        +\frac{100(\tau-.4)^3}{12a(\tau-a)}+o(1).
\]
Indeed $s e^{-\gamma}F(s)/2$ equals one up to $s=3$ and equals
$1+\int_3^s\log(t-2)/(t-1)\,dt\le1+(s-3)^2/4$ up to $3.9$.
Thus $e^{-\gamma}F(s)-2/s\le(s-3)^2/(2s)$ for $3\le s\le3.9$.
On $a\le v\le\tau-3a$ we have $v(\tau-v)\ge a(\tau-a)$.
After integrating $2/s$ exactly, the excess is at most
\[
 \frac{1}{4a(\tau-a)}\int_a^{\tau-3a}
       \left(\frac{\tau-3a-v}{a}\right)^2\,dv
       =\frac{(\tau-4a)^3}{12a^3(\tau-a)} .
\]
Here $a^{-2}=100$ and $4a=0.4$.

In the enlarged switched boxes the prime number theorem gives a total
number of triples at most $(|I|/L)(J_3+o(1))$, where
\[
 J_3=\int_a^b\int_b^{(1-v)/2}\frac{dw\,dv}{v w(1-v-w)}
      =\int_a^b\frac{\log(2-3v)}{v(1-v)}\,dv .
\]
To see the factor $|I|$, fix the first two primes at logarithmic
exponents $v,w$. The third lies in $I'/(r_1r_2)$, of length
$|I|/(r_1r_2)$, with prime density $(1+o(1))/((1-v-w)L)$.
Ordering the two larger primes gives $w\le(1-v)/2+O(1/L)$.
Equivalently apply the prime number theorem with arbitrary logarithmic
saving in each polynomial-sized box. Its relative side error is
$O(L^{-2})$ in value, so padding the two product endpoints changes
$|I|$ by $O(NL^{-2})$ and the ordering boundary by $o(1)$ in
exponent; the integrand is bounded on the compact domain.
Use the upper linear sieve at $s=2$, level $N^\tau$ and cutoff
$N^{\tau/2}$ on $N-r_1r_2r_3$. Since $F(2)=e^\gamma$, the half
subtraction costs at most $(J_3/\tau+o(1))\mathcal M_I$.

Here are elementary bounds sufficient for (10). They also specify
a reproducible finite estimate of the sign:
\[
 2\log(\tau/a-1)/\tau>5.554,\qquad
 \text{single loss}<4.475,\qquad J_3<0.500 .
\]
For the last inequality use the left sum on 256 equal subintervals
of $[1/10,1/3]$: the nonnegative numerator decreases and the
denominator increases. All logarithms can be bounded rationally by
$2\sum_{j=0}^{127} t^{2j+1}/(2j+1)$,
$t=(x-1)/(x+1)$ for $x\ge1$, with upper remainder
$2t^{257}/(257(1-t^2))$. Thus the lower coefficient exceeds
$5.554-4.475-0.500/.49>0.05$ before its $o(1)$ error.
Taking $\theta_0=1/3$, $\theta_1=2/3$ proves the required central count.

\end{document}